\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}

\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}

\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\Irr}{\operatorname{Irr}}\newcommand{\Aut}{\operatorname{Aut}}

\hypersetup{pdftitle={Word equations in finite groups, unramified Brauer groups and the genus of homology classes},pdfauthor={Eren Ercan}}
\title[Word equations and homology]{Word equations in finite groups, unramified Brauer groups and the genus of homology classes}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For every $k$ we construct finite perfect groups with isomorphic
Schur multipliers and identical solution counts for every system of
word equations on at most $k$ variables, with arbitrarily prescribed
Bogomolov multipliers. The same prescription is possible with equal
counts for every single word on any number of variables. We realize
matrix rank as the least surface genus of each class in second group
homology. Strongly isospectral projective threefolds with isomorphic
integral homology and one rational Chow motive can have arbitrary
finite abelian quotients of torsion by torus classes. Over finite
fields we prescribe crystalline torsion while preserving point counts
and all curve-lift counts up to any given genus.
\end{abstract}
\maketitle
\tableofcontents

\section*{Which equations distinguish two finite groups?}
A test may bound the number of variables, or it may permit arbitrarily
many variables and ask for a single equation. Both tests lose integral
information. The loss persists for perfect groups, even when their
Schur multipliers are fixed.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}L{.32\linewidth}Yl@{}}
\toprule
Data kept equal & Data prescribed independently & Result\\\midrule
All systems on $k$ letters & Maximal solvable quotient, abelian & Theorem~\ref{main}\\
Point counts and curve lifts & Crystalline torsion at several primes & Theorems~\ref{main2}, \ref{curves}\\
Integral homology and rational motive & Least embedded genus of each torsion class & Theorem~\ref{geom}\\
Every single word & Unramified Brauer group & Theorem~\ref{main2-33}\\
All systems on $k$ letters, in perfect groups & Unramified Brauer group and the quotient by torus classes & Theorem~\ref{th:hide}, Corollary~\ref{toral}\\
\bottomrule
\end{tabularx}
\end{center}

The last two constructions have different mechanisms. A word counts
matrices one Smith type at a time. Two simultaneous commutators can
detect whether rank-one matrices share a direction. To preserve
every system on $k$ letters, we instead place a relation among many
rank-one matrices so that each small collection of their rows and
columns extends to bases. Section~\ref{hidden} proves that arbitrary
powers in a system do not remove this obstruction.

\par\bigskip\Needspace{6\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{I. All systems in boundedly many variables}}\begin{center}\large\bfseries I. All systems in boundedly many variables\end{center}\nopagebreak\label{partI}

\section{Homomorphisms into and out of finite groups}
A $k$-tuple in a group $G$ gives a map from the free group $F_k$ to $G$. Its kernel records every equality and inequality of words on that tuple. Equivalently it specifies the isomorphism type of its generated subgroup with the ordered generators marked.
\begin{theorem}\label{index:theorem-37001}\label{main}
Fix $k\ge1$ and finite abelian groups $A_1,\ldots,A_s$. There exist a finite perfect group $E$ and central subgroups $C_i\cong A_i$ such that, for $G_i=(E/C_i)\times A_i$:
\begin{enumerate}
\item $E^k$ and $G_i^k$ admit a bijection preserving the kernel in $F_k$ of every tuple and intertwining the action of $\Aut(F_k)$ by change of generators.
\item A bijection $E\to G_i$ intertwines all integer power maps simultaneously.
\item Every nonidentity $c\in C_i$ has commutator length in $E$ greater than $\lfloor k/2\rfloor$.
\end{enumerate}
The groups may all have a nilpotent normal subgroup of class at most two with quotient $A_5$. For a fixed list, $\log |E|=O_{A_1,\ldots,A_s}((k+1)^2)$. The maximal solvable quotient of $G_i$ is exactly $A_i$. For an all-trivial list one can simply take $E=A_5$.
\end{theorem}
For every group $D$ generated by at most $k$ elements the numbers of homomorphisms $D\to E$ and $D\to G_i$ therefore agree. The numbers of injective homomorphisms and of subgroups isomorphic to any such finite $D$ agree as well. Equations here have no named group coefficients. Their lengths and their number are unrestricted. In the other direction $|\Hom(G_i,B)|=|\Hom(A_i,B)|$ for every solvable $B$, whereas the perfect member has only the trivial homomorphism to $B$. Already at $k=2$ the incoming data include the number of copies of every finite simple group, by two-generation \cite{gk}. The tuple bijection can depend on $k$; it is defined on tuples and need not act coordinatewise.

\section{An explicit central extension}
It suffices initially to handle the cyclic factors of a fixed order $p^a$. Put $R=\Z/p^a$, let $d$ be their largest multiplicity in the list, and increase $k$ to at least two. Let $J=A_5$. For $p\ne5$ let $J$ act on five letters, and for $p=5$ let it act on its six Sylow five-subgroups. In either case the degree $b$ is a unit of $R$. The sum-zero submodule $H\subset R^b$ is free of rank $h=b-1\le5$, with an invariant perfect dot product. It has zero coinvariants: the permutation module splits as the sum-zero part and the constant line; the latter maps isomorphically to the coinvariants of the whole transitive permutation module since $b$ is a unit. The dual $H^*$ has the same properties.

Choose $t=2(hk+1)d$, $V=(H\oplus H^*)^t$ and $W=\bigwedge^2R^t$. Write $v\in V$ as columns $X_1,\ldots,X_h,Y_1,\ldots,Y_h\in R^t$ using a basis of $H$ and its dual. Define
\[
      f(v,v')=\sum_{j=1}^h X_j\wedge Y'_j,\qquad
      (v,z)(v',z')=(v+v',z+z'+f(v,v')) .
\]
The contraction is independent of basis and $J$-invariant. Bilinearity gives a group on $V\times W$; let $E=(V\times W)\rtimes J$ and $Q=E/W=V\rtimes J$. Each elementary wedge in $W$ is a commutator of pure primal and pure dual vectors in distinct positions. Hence the derived subgroup contains $W$. The quotient $Q$ is perfect since $J$ is perfect and $V_J=0$, so $E$ is perfect.

Divide the $t$ positions into $d$ successive blocks of size $2(hk+1)$. In each block let $\Omega_b$ be the sum of the wedges of its successive disjoint pairs of basis vectors. Write $C=\sum_b R\Omega_b$. This is a free direct summand of $W$. After reduction modulo $p$ every nonzero combination of the $\Omega_b$ has alternating rank at least $2hk+2$, in every characteristic. Here the rank of a bivector is the rank of its contraction map from the dual space.
\begin{lemma}\label{index:lemma-37001}\label{local}
For each subgroup $T\le Q$ generated by at most $k$ elements and each coordinate summand $C'\subseteq C$, the inverse image $E_T$ of $T$ has a retraction onto $C'$. In particular there is an isomorphism over $T$,
\[
                E_T\ \simeq\ (E_T/C')\times C',
\]
inducing the standard projection to its first factor and the identity on $C'$.
\end{lemma}
\begin{proof}
Take the $2hk$ columns of the vector parts of a generating tuple of $T$, padding if necessary. Their span lies in a free direct summand $M\subset R^t$ of rank at most $2hk$, by Smith form on their matrix. An element of $J$ only remixes these columns; multiplication and inverses in $Q$ only add, negate and remix them. Hence all columns of every element of $T$ lie in $M$. The central correction for multiplying elements of $E_T$ has the form $f(v,jv')\in\bigwedge^2 M$.

Reduction of $\bigwedge^2M$ modulo $p$ has alternating rank bounded by $\operatorname{rank}M$ on each element. It meets the reduced span of the $\Omega_b$ trivially. As both modules are free direct summands of $W$, bases of the two can be extended jointly to an $R$-basis: extend them modulo $p$ and lift the additional vectors, obtaining a matrix with unit determinant. Project to $C'$ along the other basis vectors, getting $\lambda_T:W\to C'$ zero on $\bigwedge^2M$. For $(v,z)j\in E_T$ the map $(v,z)j\mapsto\lambda_T(z)$ is now a group homomorphism and fixes $C'$. This gives the isomorphism.
\end{proof}

For each ordered tuple in $Q^k$ use the isomorphism of Lemma~\ref{local} for its generated subgroup $T$, choosing it once for each $T$. It bijects the tuples over those fixed entries in $Q$, preserving every word relation. An automorphism of $F_k$ preserves $T$, so the same isomorphism acts on the new tuple, proving equivariance. If $c\ne1$ in $C'$ were a product of $g$ commutators with $2g\le k$, the projections of the commutator inputs would generate such a $T$. Its retraction kills all commutators and fixes $c$, a contradiction.

Take the product of these constructions over the finitely many distinct elementary-divisor orders in the list. For each row select a coordinate summand in each factor with the requested multiplicity. The local splittings still hold over every $k$-generated subgroup of the product quotient: restrict the coordinatewise isomorphisms over its projections, which fix their quotient coordinates. This proves assertions (1) and (3), including the trivial-list case. In each factor $|E|=60\,(p^a)^{2ht+\binom t2}$, which gives the bound. To obtain a single quotient $A_5$ across all elementary-divisor orders, retain only the diagonal $J$ in the product of top groups. The base remains the direct product of the class-two primary groups; it is nilpotent of class at most two. Its abelianization has zero $J$-coinvariants, so the resulting group is perfect. Each coordinate retraction restricts to the preimage of $T$ in this subgroup, and their product still retracts onto the entire selected central subgroup. Adding the selected abelian factor to its central quotient preserves the same nilpotent-by-$A_5$ description.

\section{Compatibility of all powers}
We include the mechanism because the choices of splittings for different subgroups $T$ can differ. Let $C'$ be a central abelian $p$-group in a finite group $E$. Suppose
\begin{equation}\label{condition}
 x^{p^r}y^{-p^s}\in C'\quad\Longrightarrow\quad
 x^{p^r}y^{-p^s}\in p^{\min(r,s)} C'
\end{equation}
for all $x,y,r,s$, with nonnegative exponents $r,s$. Lemma~\ref{local} gives this property: project $x,y$ to $Q$ and apply the retraction over the subgroup they generate. Under condition~\eqref{condition}, the projection $E\to B=E/C'$ has a set-theoretic section preserving every power. We give the construction.

For a $p$-element $b\in B$ and every $v^{p^r}=b$, the possible $p^r$th powers of lifts of $v$ form a coset in the fibre over $b$ of $p^r C'$. Condition~\eqref{condition} makes any two such cosets compatible, since the smaller of the two exponents specifies the larger subgroup. They are nested; their intersection $L_b$ is nonempty. For $b=1$ it contains the identity, by comparing to the powers of the identity with arbitrarily large exponents. For $b\ne1$ the largest possible depth of a root is finite, and its coset is exactly $L_b$. Thus $L_{b^p}\subseteq(L_b)^p$, by using that deepest root at one further power. Raising to an integer prime to $p$ transports $L_b$ onto $L_{b^u}$ whenever $p\nmid u$, since all lifts of $p$-elements are $p$-elements and such powering acts bijectively on them and on the root sets. Choose lifts of the generators of cyclic $p$-subgroups in increasing order of their order, choosing in $L_b$ a lift whose $p$th power is the previously chosen lift of $b^p$. Assign its powers to the other generators of that cyclic subgroup. The compatibility just proved makes this a section preserving all powers on $p$-elements. Each prime-to-$p$ element of $B$ has a unique lift of prime-to-$p$ order, by taking the prime-to-$p$ part of any lift. When its projection commutes with a $p$-element, every lift of that $p$-element commutes with the unique prime-to-$p$ lift by uniqueness under conjugation. Multiplying the sections on the primary and prime-to-$p$ parts of each element gives the required section on all of $B$. Consequently $(b,c)\mapsto s(b)c$ gives the asserted simultaneous power bijection. Apply this in each elementary-divisor factor. Each power isomorphism commutes with projection to its top group $J$, since its first output coordinate is the quotient by a central subgroup of the base. Their product therefore restricts to the diagonal-$J$ construction. This completes Theorem~\ref{main}.

For a random-walk consequence, let $S_g$ be the support of the product of $g$ independent uniform commutators in $E$. If $4g\le k$, its translates by $C_i$ are disjoint: an intersection would express a nontrivial element of $C_i$ as a product of at most $2g$ commutators. Hence $|S_g|/|E|\le1/|A_i|$, and the total variation distance of that product from uniform is at least $1-1/|A_i|$.

\section{Surface counts and their size obstruction}
Let $\Sigma_g$ be the closed orientable surface of genus $g$, and let
$\zeta_G(s)=\sum_{\chi\in\Irr(G)}\chi(1)^{-s}$. The surface counting formula is
\[
 |\Hom(\pi_1\Sigma_g,G)|=|G|^{2g-1}\zeta_G(2g-2).
\]
One derivation uses Schur orthogonality: the average of $\chi([x,y])$ for independent uniform $x,y$ equals $1/\chi(1)$. The mean representation matrix of a commutator is consequently $I/\chi(1)^2$, since the distribution is central. Independence raises that scalar to the $g$th power, and the regular character extracts the probability that the product is one. Thus each prescribed finite initial segment of the even representation-zeta values can agree exactly while $\lim_{s\to\infty}\zeta_G(s)=|G^{\rm ab}|$ takes the prescribed values, including one.

For the action of the mapping class group of $\Sigma_g$ on $\Hom(\pi_1\Sigma_g,G)/G$, consider its complex permutation representation. The trace at a mapping class $\phi$ counts fixed conjugacy orbits. It equals
\[
 |G|^{-1}\,\#\{(\rho,u):u\rho(\,\cdot\,)u^{-1}=\rho(\phi_*\,\cdot\,)\},
\]
because a fixed orbit contributes $|G|$ pairs by orbit--stabilizer. This is a count of equations in $2g+1$ variables, or equivalently a homomorphism count for the mapping torus divided by $|G|$. Therefore the complex representations for the groups in Theorem~\ref{main} are isomorphic whenever $2g+1\le k$: factor the actions through their common finite image on the product and use equality of characters. This gives equivalence of the surface mapping class group representations in untwisted finite gauge theory through arbitrary genus. More generally, the cardinality $|\Hom(\pi_1 M,G)|/|G|$ of the groupoid of flat $G$-bundles agrees on any connected closed manifold whose fundamental group has at most $k$ generators.

\begin{corollary}\label{index:corollary-37001}
Suppose groups $G,H$ of common order $n$ have identical marked $k$-tuple counts, $k\ge2$. Put $m=\lfloor k/2\rfloor-1$ and $\Delta=\bigl||G^{\rm ab}|-|H^{\rm ab}|\bigr|$. Then
\[
                 n\ \ge\ \Delta (m+2)^2 m!(m+2)!/2 .
\]
For different abelianization orders this gives $\log n=\Omega(k\log k)$ along any sequence with $k\to\infty$.
\end{corollary}
\begin{proof}
The two multisets of points $x=\chi(1)^{-2}$ have equal moments through degree $m$ by the surface formula. Apply these identities to
\[
                 P(x)=\prod_{b=2}^{m+1}\frac{b^2x-1}{b^2-1}.
\]
The degree-one characters contribute the signed difference of abelianization orders. Degrees two through $m+1$ give zero, and for larger degrees all contributions have the same sign with absolute value at most $2/(m!(m+2)!)$. Either group has at most $n/(m+2)^2$ characters of these larger degrees by the sum of squared degrees. The absolute difference of the two same-sign tails is at most the larger absolute tail. This proves the bound, including $m=0$.
\end{proof}

For a combinatorial application, regard the multiplication tables as Latin squares. Every Latin subsquare in a group table consists of a row coset $aD$, a column coset $Db$, and symbol set $aDb$ for a subgroup $D$: translate a selected row and column to the identity. The translated row set, column set and product set then all coincide by inclusion and equal sizes, giving a finite multiplicatively closed subset containing the identity. Thus the groups have equally many subsquares of every specified subgroup type generated by at most $k$ elements. Nevertheless the sandpile groups of the whole Latin-square graphs distinguish the different prescribed abelianizations.

\begin{proposition}\label{index:proposition-800001}\label{latin:recovery}
For the groups just constructed, the sandpile group of the
Latin-square graph determines the abelianization.
\end{proposition}
\begin{proof}
Write $n=|G|$, $A=G^{\rm ab}$ and let $M$ be the cell-by-line
incidence matrix with one column for each row, column and symbol.
The Laplacian of the cell graph is $3nI-MM^{\mathsf t}$. Fix a
prime $p$ dividing $n$, let $a=v_p(n)$ and put $R=\Z/p^j$ for
$1\le j\le\lfloor a/2\rfloor$. In our construction $|A|^2$ divides
$n$ by the order formula. The kernel $W$ of $M$ over $R$ consists
of the three functions
\[
  x\mapsto u+\chi(x),\qquad y\mapsto v+\chi(y),\qquad
  z\mapsto-u-v-\chi(z)
\]
with $u,v\in R$ and $\chi\in\Hom(A,R)$. Indeed substitute the
identity in either variable of the equation for a cell. Each
coordinate of a kernel vector is constant on fibres of $G\to A$,
whose size is divisible by $p^j$. Thus $W\subset W^\perp$.
By finite character duality $\operatorname{im}M^{\mathsf t}=W^\perp$,
so the image of the Laplacian modulo $p^j$ has size
\[
           p^{3nj-4j}/|\Hom(A,R)|^2.
\]
The graph is connected, and the Laplacian cokernel is the sandpile
group plus one free generator. Its torsion order determines $n$,
since the two positive eigenvalues $2n,3n$ have multiplicities
$3(n-1),(n-1)(n-2)$ by the three diagonal blocks $nI$ and six
off-diagonal all-ones blocks of $M^{\mathsf t}M$. The resulting
tree count $(2n)^{3(n-1)}(3n)^{(n-1)(n-2)}/n^2$ increases strictly
for $n\ge2$. Successive differences of
$\log_p|\Hom(A,\Z/p^j)|$ count the cyclic factors of order at
least $p^j$. The indicated range covers them all.
\end{proof}

For a covering-space consequence embed the groups by their regular actions in the same symmetric group. Counts of marked generated subgroups imply equality of fixed-point counts on their coset spaces for every subgroup generated by at most $k$ elements: a subgroup contained in a regular permutation group acts freely, and all free actions of the same abstract group and degree are permutation isomorphic. Thus for every map into a common base the associated finite covers have equally many lifts whenever the image of its fundamental group has generator rank at most $k$. For curves over finite fields this gives equality of the zeta functions of all fixed-degree Hom schemes up to any prescribed genus while the target surfaces have arbitrary prescribed crystalline torsion; see Part~II.

\begingroup
\newcommand{\Q}{\mathbb Q}\let\F\undefined
\newcommand{\F}{\mathbb F}\let\Z\undefined
\newcommand{\Z}{\mathbb Z}\newcommand{\Pic}{\operatorname{Pic}}\let\Hom\undefined
\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\cris}{\mathrm{cris}}\newcommand{\dR}{\mathrm{dR}}
\par\bigskip\Needspace{6\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{II. Surfaces over a fixed finite field}}\begin{center}\large\bfseries II. Surfaces over a fixed finite field\end{center}\nopagebreak\label{partII}

\begin{research}\label{index:research-37001}
What is the smallest order of a perfect group indistinguishable from a group with a prescribed nontrivial abelian direct factor by all systems in $k$ variables, as $k$ grows?
\end{research}

\section{The prescription}
Fix a finite set $P$ of primes. For each $p\in P$ and each row $1\le i\le s$, choose an arbitrary finite abelian $p$-group $T_{i,p}$, including the trivial group. Put $A_i=\prod_{p\in P}T_{i,p}$ and $r_{i,p}=\dim_{\F_p}T_{i,p}/pT_{i,p}$. For an abelian group $A$ the notation $A^D$ means the diagonalizable group scheme of characters of the constant group $A$. Let $R$ be the localization of $\Z$ at the complement of the union of the prime ideals in $P$.
\begin{theorem}\label{index:theorem-37002}\label{main2}
There are smooth projective geometrically connected relative surfaces $X_i/R$, with relatively ample canonical bundles, that are finite étale covers of one relative surface. Mutually inverse relative rational Chow correspondences over $R$ identify their effective rational Chow motives on the generic fibre and on every residue fibre. For each $p\in P$ write $X_{i,p}$ for the surface over $\F_p$.
\begin{enumerate}
\item The numbers $|X_{i,p}(\F_{p^a})|$ agree for every $a\ge1$. The torsion Picard scheme $\Pic^\tau_{X_{i,p}/\F_p}$ is $A_i^D$. In particular its identity component is $T_{i,p}^D$.
\item As $\Z_p$-modules, the torsion groups in $H^2_{\cris}(X_{i,p}/\Z_p)$ and $H^3_{\cris}(X_{i,p}/\Z_p)$ are respectively $\Hom(T_{i,p},\Q_p/\Z_p)$ and its Pontryagin dual. All other crystalline degrees are torsion-free. All ranks in each degree agree across the family.
\item With $h^{a,b}=\dim H^b(X_{i,p},\Omega^a)$, one has $h^{1,0}=0$ and $h^{0,1}=r_{i,p}$. Let $b_2$ be the common second Betti number of the generic fibres. The de Rham dimensions in degrees zero through four are
\[
                 1,\quad r_{i,p},\quad b_2+2r_{i,p},\quad r_{i,p},\quad 1.
\]
The Hodge-to-de Rham spectral sequence degenerates at its first page, including at $p=2$.
\end{enumerate}
The conclusions persist over $\F_q$ for every $q=p^a$, with crystalline modules extended from $\Z_p$ to $W(\F_q)$.
\end{theorem}
In particular, for each fixed $p$ and $d$ there is a single rational motive over $\F_p$ realized by surfaces with all $h^{0,1}=0,1,\ldots,d$, with their $h^{1,0}$ identically zero. Prescribing instead $T_{i,p}=\Z/p^{a_i}$ keeps the complete Hodge diamond and all de Rham dimensions fixed while the exponent in integral crystalline cohomology takes all the prescribed values. For $P$ containing several primes both the ranks and the exponents can be prescribed independently in every column of the table.

The characteristic-zero fibres can moreover be given their normalized Kähler--Einstein metrics. These are strongly isospectral because the lifted Kähler--Einstein metric is invariant by uniqueness,
and each natural eigenspace downstairs is the corresponding subgroup
fixed space upstairs. Equal permutation characters give equal dimensions.

The use of free finite-group actions on complete intersections to vary the Picard scheme goes back to Serre and Raynaud; see Kothari \cite{kot} for these constructions and for large Hodge jumps. The additional constraint here is the single rational Chow motive in each fibre for a simultaneous prescription of the complete integral groups. We obtain it by varying transitive permutation actions with the same rational module.

\section{A common smooth lift}
Apply Theorem~\ref{main} to $A_i$ to obtain finite groups $H_i$
with $H_i^{\rm ab}=A_i$ and equal counts of each element order.
Embed the $H_i$ in a common symmetric group $G$ via their regular actions. An element of order $m$ gives only $m$-cycles. Thus the subgroups meet every conjugacy class in the same number, and $\Q[G/H_i]$ are isomorphic. Indeed the determinant of an intertwiner is a polynomial on a rational vector space. It is nonzero somewhere over $\mathbb C$ by character theory, hence also somewhere over $\Q$.

Choose enough copies of the regular representation over $\Z$ so that in $\mathbb P^n$ the locus with nontrivial geometric stabilizer has codimension greater than two in every characteristic under consideration. Indeed a nonidentity element of order $a$ permutes the basis in cycles of length $a$; any individual eigenspace has dimension at most the number of these cycles, also in modular characteristic. The complement is a free locus for the constant finite étale group $G$.

Form the quotient by taking Proj of the graded ring of invariant polynomials. Since $G$ permutes monomials, orbit sums give an integral basis of each homogeneous invariant module and the construction commutes with reduction at every prime. Take a sufficiently divisible Veronese so that its ring is generated in degree one, obtaining a projective embedding of the quotient. The pullbacks of homogeneous equations in this embedding are homogeneous $G$-invariant polynomials of fixed degrees in the original projective space. Redundant generators may be kept in this embedding. This single choice works over $R$ and over its residue fields.

At each $p$, the free locus downstairs is smooth: its inverse image is smooth and the quotient there is a finite étale torsor. Intersect the quotient with $n-2$ high-degree hypersurfaces as follows. At each stage require a smooth section of the current smooth open on the free locus. Require also nonvanishing at a closed point of every component of the current intersection with the bad locus. These finitely many points impose only Taylor conditions away from the open. Poonen's finite-field Bertini theorem with Taylor conditions supplies such equations in every sufficiently large degree \cite[Theorem 1.2]{poon}. Each cut decreases the dimension of the bad intersection until it is empty. Degrees at each step can be chosen the same across the finitely many primes. The final inverse image upstairs is a smooth projective complete-intersection surface, since it lies in the étale locus and is cut out in the expected dimension. Projective dimension ensures nonemptiness, and the complete intersection is geometrically connected. Choose the degrees sufficiently large for adjunction to give ample canonical bundle.

Lift the coefficients of the downstairs hypersurfaces simultaneously by the Chinese remainder theorem. In characteristic zero the corresponding general choices have a smooth free complete intersection by Bertini and the same dimension bound. The integral coefficient tuples satisfying the chosen residue conditions are Zariski dense, so the lifts can be chosen in this open. Denote the resulting complete intersection over $R$ by $Z$. The fibrewise complete-intersection criterion for flatness, followed by the fibrewise smoothness criterion, gives a smooth projective relative surface. The action is free on every geometric fibre. The quotient maps are finite étale torsors for their respective subgroups, so $X_i=Z/H_i$ and $Z/G$ are smooth projective over $R$. Ampleness of the relative canonical line bundle descends along these finite surjections.

The quotient maps and the graphs of elements of $G$ are defined over $R$. Their composition identities hold for relative rational Chow correspondences by the same disjoint-graph fibre-product computation as over a field. In each fibre the projector $e_i=|H_i|^{-1}\sum_{h\in H_i}h$ on the rational Chow motive of $Z$ has image $h(X_i)$ by finite étale pullback and pushforward. The permutation modules $\Q[G]e_i$ are isomorphic; semisimplicity gives a conjugating unit for these projectors in $\Q[G]$. Its graph correspondence gives the motive isomorphisms over the relevant ground fields. In particular the $\ell$-adic trace formula for $\ell\ne p$ proves the asserted equalities of point counts. This also proves equality of rational Betti ranks on the generic fibres.

\section{Descent of the Picard scheme}
Let $Z_0$ be a geometric special fibre. The Koszul resolution for a projective complete-intersection surface yields $H^1(Z_0,\mathcal O(k))=0$ for every integer $k$. The restricted Euler sequence gives $H^0(\Omega^1_{\mathbb P^n}|_{Z_0})=0$. The conormal sequence and the preceding vanishing in all twists therefore give $H^0(\Omega^1_{Z_0})=0$. In particular the identity component of the Picard scheme of $Z_0$ is trivial, since its tangent space vanishes. Étale Lefschetz for a smooth complete intersection of dimension at least two gives $\pi_1^{\rm et}(Z_0)=1$, so Kummer theory excludes prime-to-$p$ torsion line bundles.

To see that the geometric Picard group also has no $p$-torsion, represent a line bundle by a divisor $D$ with $pD=\mathrm{div}(f)$. The logarithmic differential $df/f$ is regular: locally write $f=u g^p$ with $u$ a unit and $g$ a local rational equation for $D$. It vanishes by $H^0(\Omega^1)=0$. The base is perfect and the function field is separably generated, hence the kernel of its differential is its subfield of $p$th powers. Thus $f$ is a $p$th power, making $D$ principal. Since $\Pic^0$ is trivial and the Néron--Severi group is finitely generated, the numerically trivial Picard group scheme $\Pic^\tau_{Z_0}$ is trivial. This case also follows from the flat-cohomology Lefschetz theorem of Cotner and Zavyalov~\cite{cz}.

For $Z\to X_i$ on a special fibre, the kernel of pullback on Picard functors is the Cartier dual of the abelianization of $H_i$. Indeed after an fppf base change trivializing the pulled-back line bundle, descent consists of an $H_i$-linearization of the trivial bundle. Since $Z$ is proper with geometrically connected reduced fibres, its units over any base come from the base; these linearizations are precisely the characters of the constant group $H_i$. Changing the trivialization leaves the character fixed. All such bundles are numerically trivial by finite pullback. Conversely every numerically trivial class pulls back into the trivial $\Pic^\tau$ upstairs. This identifies $\Pic^\tau_{X_i}$ with $A_i^D$ as group schemes over $\F_p$. Its tangent dimension is $r_{i,p}$; pullback of differentials along an étale surjection is injective, giving $h^{1,0}(X_i)=0$.

\section{Integral de Rham descent}
Base change the lift to $W=\Z_p$. For a smooth proper lift its relative de Rham cohomology computes the crystalline cohomology of its special fibre \cite{bo}. The complex of derived global sections is perfect over $W$ and its derived reduction is the de Rham complex on the special fibre. The first de Rham group on the special fibre upstairs vanishes by the two coherent vanishings just proved. The universal coefficient sequence over $W$ gives
\[
 H^1_{\dR}(Z/W)=0,\qquad H^2_{\dR}(Z/W)[p]=0,
\]
where the first equality also uses Nakayama's lemma. Furthermore $H^0_{\dR}(Z/W)=W$.

Descent along the finite étale $H_i$-torsor gives the spectral sequence
\[
 E_2^{a,b}=H^a\bigl(H_i,H^b_{\dR}(Z/W)\bigr)
       \ \Longrightarrow\ H^{a+b}_{\dR}(X_i/W).
\]
Indeed the augmented Čech nerve is faithfully flat, every sheaf of differentials pulls back under the étale maps, and its higher levels are disjoint unions of copies of $Z$ indexed by tuples in $H_i$. The resulting double complex gives the indicated group cochains.

In total degree two the term $E_2^{2,0}=H^2(H_i,W)$ has no surviving possible incoming differential because $H^1_{\dR}(Z/W)=0$. It has no outgoing differential. The middle filtration term $(1,1)$ vanishes, and the remaining quotient is a submodule of the torsion-free $H^2_{\dR}(Z/W)^{H_i}$. Thus the torsion is exactly $H^2(H_i,W)$. Apply cohomology to $W\subset\Q_p$: positive cohomology with $\Q_p$ vanishes by averaging, so
\[
 H^2(H_i,W)=H^1(H_i,\Q_p/W)=\Hom(A_i,\Q_p/W).
\]
Integral de Rham duality identifies degree-three torsion with $\operatorname{Ext}^1_W(H^2_{\dR},W)$, the dual of the finite degree-two torsion. In degree one the descent gives $H^1(H_i,W)=0$; degree zero is $W$. Derived duality then gives $H^4_{\dR}=W$: its possible torsion pairs with degree one and its rational rank is one. The remaining ranks are $0,b_2,0$ in degrees one through three by characteristic-zero comparison and the finite fundamental groups of the generic fibres. Derived reduction now gives the displayed de Rham dimensions. Witt base change gives the asserted extension-field version.

Finally $\chi(\mathcal O)$ and $\chi(\Omega^1)$ on each smooth projective lift have the same values on its two fibres. Their generic values agree across $i$ by rational Hodge realization. Write $g$ and $h$ for the common generic $h^{0,2}$ and $h^{1,1}$, so $b_2=2g+h$. Serre duality and the preceding vanishings give the special coherent dimensions
\[
 h^{0,2}=h^{2,0}=g+r_{i,p},\qquad h^{1,1}=h,\qquad
 h^{2,1}=r_{i,p},\qquad h^{1,2}=0 .
\]
The sums on each diagonal agree with the de Rham dimensions just computed. Any nonzero differential would decrease a diagonal sum. This proves degeneration in all characteristics covered by the theorem.
\section{Counting all maps from curves of bounded genus}
\begin{theorem}\label{index:theorem-37003}\label{curves}
Fix $g_0$ in addition to the entire torsion prescription. The same arithmetic family can be chosen so that at every selected prime the following holds. For every smooth projective geometrically connected curve $D$ of genus at most $g_0$ over any finite residue extension, and every map from $D$ to the common base surface $B$, the numbers of lifts to each $X_i$ are equal. In particular the Hom schemes of each fixed degree from $D$ to $X_i$ have the same zeta functions. Degrees are taken with respect to the pullbacks of a single ample line bundle on $B$.
\end{theorem}
\begin{proof}
Use the stronger finite-group realization in Part~I, with $k=2g_0+1$. In addition to the prescribed abelianizations, the groups $H_i$ now contain equally many subgroups isomorphic to each abstract group generated by at most $k$ elements. Their orders remain equal. Use their regular embeddings in $G=S_n$ as before.

For every $k$-generated $U\leq G$ the sets $G/H_i$ have equal numbers of $U$-fixed points. Indeed the number is $|N_G(U)|/|H_i|$ times the number of subgroups of $H_i$ conjugate in $G$ to $U$. If the action of $U$ on the $n$ letters is not free this latter number is zero, since $H_i$ acts regularly. If the action is free, every subgroup of $H_i$ abstractly isomorphic to $U$ is conjugate to it in $S_n$: both actions are the same number of regular orbits. The stronger input gives precisely the needed equality.

Over an algebraically closed field a smooth projective curve of genus $g$ has étale fundamental group topologically generated by at most $2g$ elements, by lifting the curve to characteristic zero and the specialization surjection for geometric fundamental groups \cite{sgai}. Its arithmetic fundamental group over a finite field needs at most one further generator, lifting Frobenius. Thus the image of the monodromy of the pulled-back $G$-torsor $Z\to B$ over $D$ is a group $U$ covered by the fixed-point calculation. Lifts of the original map are sections of the associated finite étale cover of $D$, counted by those fixed points. This works over every finite extension and separately for each base map. Summing over maps of the indicated degree gives the point counts of the Hom schemes: their fixed-degree strata are of finite type by the graph construction in the Hilbert scheme, since the source and degree fix the Hilbert polynomial of the graph. Equality over all extensions gives the zeta assertion.
\end{proof}

\section{The first modulus that sees an exponent}
For $s\ge1$ put $W_s=\Z/p^s$. Descent in degree one on the lifted torsor gives, naturally in $s$,
\[
 H^1_{\dR}(X_i/W_s)=\Hom(A_i,W_s).
\]
Indeed $H^1_{\dR}(Z/W_s)=0$ by derived reduction and the integral calculation upstairs. The row of degree zero in the descent spectral sequence is ordinary group cohomology with trivial coefficients $W_s$. Consequently the length of this one cohomology module is $\sum_j\min(s,e_j)$ when $T_{i,p}=\bigoplus_j\Z/p^{e_j}$. Its successive first differences recover the complete list of exponents.

There is also a statement about complexes. Over the principal ideal domain $W$, a bounded perfect complex splits in the derived category into its cohomology modules in their respective degrees: the truncation extensions split because $\operatorname{Ext}^{\ge2}=0$. A summand of order $p^e$ in degree two is represented by $W\xrightarrow{p^e} W$ in degrees one and two. Its dual contributes the same two-term complex in degrees two and three. Free cohomology contributes the common zero-differential summands. Thus the elementary divisor multiplicities of the prescription are exactly the ranks of the $e$th differentials from degrees one to two and from two to three in the $p$-Bockstein spectral sequence. This follows directly by lifting the degree-one generator of the two-term complex and dividing its differential by $p^e$.

For example, use two surfaces with respective groups $\Z/p^k$ and $\Z/p^{k+1}$. They have isomorphic underlying de Rham complexes after derived reduction modulo $p^k$, the same rational Chow motive, and the same Hodge diamond. Their first de Rham groups over $W_{k+1}$ have lengths $k$ and $k+1$. Hence the least modulus distinguishing the underlying complexes can be prescribed at any depth.

The corresponding calculation holds over the semilocal principal ideal domain $R$. Indeed the integral cohomology modules are finitely generated, their rational ranks are fixed, and all their local primary torsion is given by the computations over $\Z_p$ for $p\in P$. Thus their degrees zero through four have the following isomorphism types:
\[
 R,\quad 0,\quad R^{b_2}\oplus\Hom(A_i,\Q/R),
       \quad A_i\otimes R,\quad R .
\]
The free splitting is noncanonical. The same truncation argument over $R$ recovers the complete underlying perfect relative de Rham complex. The point counts in all the selected characteristics and the rational correspondences over $R$ are fixed throughout this prescription.

\begin{research}\label{index:research-37002}
Can the full graded crystalline torsion and its Frobenius action be prescribed among surfaces in one rational isogeny class of motives with identical point counts?
\end{research}

\par\endgroup

\begingroup
\let\Q\undefined
\let\Q\undefined \newcommand{\Q}{\mathbb Q}\let\Z\undefined
\let\Z\undefined \newcommand{\Z}{\mathbb Z}\let\F\undefined
\let\F\undefined \newcommand{\F}{\mathbb F}\let\rk\undefined
\newcommand{\rk}{\operatorname{rk}}\let\Hom\undefined
\let\Hom\undefined \newcommand{\Hom}{\operatorname{Hom}}\let\cl\undefined
\let\cl\undefined \newcommand{\cl}{\operatorname{cl}}\let\wt\undefined
\newcommand{\wt}{\operatorname{wt}}\let\Aut\undefined
\let\Aut\undefined \newcommand{\Aut}{\operatorname{Aut}}
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{III. Surface genus and matrix support}}\begin{center}\large\bfseries III. Surface genus and matrix support\end{center}\nopagebreak\label{partIII}

\section{The genus of each homology class}
\begin{corollary}\label{index:corollary-33001}\label{opening}
For every $N\ge1$ there exist smooth canonically polarized projective threefolds $X_1,\ldots,X_N$ having isomorphic rational Chow motives, isomorphic integral homology in all degrees, and strongly isospectral normalized K\"ahler--Einstein metrics. The unique order-two class in $H_2(X_j,\Z)$ has minimum embedded genus $j$. It equals $[D_j]-\deg(D_j)[\ell_j]$ with $D_j$ a smooth algebraic curve of genus $j$ and $\ell_j$ a line. Every integral degree-four cohomology class is algebraic.
\end{corollary}
The proof in Theorem~\ref{geom} takes the $N$ one-dimensional binary codes generated by words of weights $1$ through $N$.
Write $g_G(a)$ for the least genus of a closed connected oriented surface equipped with a map to $BG$ sending its fundamental class to $a\in H_2(G,\Z)$. Write $d_G(a)$ for the least number of generators of a subgroup $S\le G$ such that $a$ belongs to the image of $H_2(S,\Z)$. Both numbers vanish at zero.
\begin{theorem}\label{index:theorem-33001}\label{main-33}
Let $C$ be any additive subgroup of a rectangular matrix space over a finite field $K$ or over $R=\Z/p^e$. There exist a finite perfect group $G_C$ and an isomorphism $H_2(G_C,\Z)\cong C$ under which
\[
                g_{G_C}(M)=\rk M,\qquad d_{G_C}(M)=2\rk M
                \qquad(M\in C).
\]
Over $R$, rank is the number of nonzero Smith entries, including all nonunit entries. The construction identifies $g(M-N)$ with the rank distance of every pair. Over a prime field or $\Z/p^e$ one may take a group with precisely one nonabelian composition factor, $A_5$.
\end{theorem}
\noindent
For a Hamming code take diagonal matrices. The binary even-weight code of length four gives one genus-zero class, six genus-two classes and one genus-four class. Its seven classes of genus at most two span the multiplier and do not form a subgroup. The full rank-metric statement includes spaces where the low-rank loci are determinantal varieties over a finite field.

\section{A central extension that measures column support}
Work over $R=\Z/p^e$, including $e=1$. Choose a doubly transitive action of $J=A_n$ on $n\ge5$ letters, with $p\nmid n$. Alternatively use $J=A_5$ on five letters if $p\ne5$ and on its six Sylow five-subgroups at $p=5$, also doubly transitive. Write $H\subset R^n$ for the sum-zero module, $h=n-1$ and $b$ for its perfect dot pairing. The permutation module is $R\oplus H$, and $H_J=0$ by transitivity and invertibility of $n$.
\begin{lemma}\label{index:lemma-33001}\label{coinv}
The contraction $(H\otimes_R H)_J\to R$ induced by $b$ is an isomorphism.
\end{lemma}
\begin{proof}
The tensor square of the permutation module has two orbits on its standard basis. Its coinvariants are free of rank two and decompose as $R\oplus(H\otimes H)_J$, since the cross terms have zero coinvariants. The summand is projective and free of rank one over the local ring $R$. The perfect pairing takes a unit value, so its induced surjection onto $R$ is an isomorphism.
\end{proof}
Let $L$ be a finite free spatial module and set $V=H\otimes_R L$, $Q=V\rtimes J$. This group is perfect since $J$ is perfect and $H_J=0$. Define a central extension $E\to Q$ using $W=L\otimes_R L$ and the $J$-invariant bilinear cocycle on $V$ determined by
\[
        f(u\otimes x,v\otimes y)=b(u,v)x\otimes y.
\]
In the extension of $V$, multiply $(v,c)(w,d)=(v+w,c+d+f(v,w))$ and extend by the given $J$ action. We use the entire tensor square in every characteristic.

Let $U\to Q$ be the universal central extension. For a finite perfect group, $U$ is finite and superperfect, with kernel $H_2(Q,\Z)$; these facts follow from the universal central extension and the Hopf formula~\cite{brown}. There is a morphism $U\to E$ over $Q$. Since $V$ is abelian in $Q$, commutators of any lifts of two vectors to $U$ are central, independent of the lifts and additive in the two vectors. They are $R$-bilinear, as $R=\Z/p^e$, and unchanged when $J$ acts diagonally on both entries. By Lemma~\ref{coinv} there is therefore an $R$-bilinear function of $x,y\in L$, denoted $\beta(x,y)$ with values in the centre of $U$, such that
\[
 [\widetilde{u\otimes x},\widetilde{v\otimes y}]
      =b(u,v)\beta(x,y),\qquad
 \beta(x,y)\mapsto x\otimes y-y\otimes x\quad\text{in } W .
\]
Central groups here use additive notation. Fix a decomposition $L=X\oplus Y$. Restricting to $x\in X$, $y\in Y$ defines a homomorphism $\lambda:X\otimes Y\to Z(U)$. Projection of its image in $W$ onto $X\otimes Y$ recovers the original tensor, so $\lambda$ is injective.

\section{Rank is the surface genus}
Identify $X\otimes Y$ with matrices by the standard bases. Given input matrices $M$ of size $a\times b$, choose $X=R^{ah}$, $Y=R^{bh}$ and let $M'=M\otimes I_h$. Embed $C$ in $Z(U)$ by $M\mapsto\lambda(M')$. Put $G_C=U/\lambda(C\otimes I_h)$, where the denominator denotes the image of this embedding. Superperfectness gives the universal central extension $U\to G_C$ and identifies its kernel with $H_2(G_C,\Z)$. We use the sign convention that the lifted product of the positively oriented surface commutators is the represented class. More explicitly, a tuple in $G_C$ with $\prod_{j=1}^s[a_j,b_j]=1$ gives a map from the genus-$s$ surface; lifting its generators to $U$ evaluates its fundamental class by that product. This is the relator in the Hopf formula, and central kernel elements do not affect the choice of lifts. Thus $g_{G_C}(M)=\cl_U(\lambda(M'))$.

If $M$ has $r$ nonzero Smith entries, $M'$ is a sum of $hr$ simple tensors. Partition them into $r$ sets of $h$. For one set $\sum_{i=1}^h x_i\otimes y_i$, take a basis $u_i$ of $H$ and its $b$-dual $v_i$. The commutator of lifts of $\sum u_i\otimes x_i$ and $\sum v_i\otimes y_i$ equals $\sum\beta(x_i,y_i)$. Thus $g_{G_C}(M)\le r$, and the surface image lies in a subgroup on at most $2r$ generators.

Conversely let $S\le G_C$ have $k$ generators and carry the class of $M$. Its image in $Q$ is generated by $k$ elements. Take the $hk$ spatial columns in $L$ of their vector parts. Smith form puts them in a free summand $L_0$ of rank at most $hk$. The $J$ action remixes the $h$ columns. Hence the vector parts of every element of the image of $S$ belong to $H\otimes L_0$. In $E$ the cocycle for these elements takes values in $L_0\otimes L_0$. Reducing the central coordinate modulo $L_0\otimes L_0$ gives a homomorphism from the inverse image of this subgroup in $E$ to $W/(L_0\otimes L_0)$. Represent a preimage class in $H_2(S,\Z)$ by a closed connected oriented surface, possible in degree two by oriented bordism or the surface presentation of group homology. Its lifted product of commutators is killed by that homomorphism. Thus the tensor
\[
                  \begin{pmatrix}0&M'\\-(M')^t&0\end{pmatrix}
\]
lies in $L_0\otimes L_0$. Its contraction image has $2hr$ nonzero Smith entries. A submodule of a free module of rank $hk$ over $R$ is generated by at most $hk$ elements, and the minimal number of generators of any finite $R$-module is its dimension modulo $p$. Therefore $2hr\le hk$. This proves $d_{G_C}(M)\ge2r$, hence $g_{G_C}(M)\ge r$. The abelian base of $Q$, central extensions and central quotients preserve the number of nonabelian composition factors.

For $K=\F_{p^m}$ replace each entry by its $m\times m$ multiplication matrix over $\F_p$. The resulting matrix has $\F_p$-rank $m\rk_K M$. Choose $n\ge5$ with $h=n-1$ divisible by $m$ and $p\nmid n$, for instance $n=1+4pm$. Take $h/m$ copies of the resulting matrix in a block diagonal sum. Its rank is $h\rk_K M$, as the proof requires. This argument permits any additive subgroup of $K$-matrices, with no $K$-linearity assumption.

\section{Code distance and isomorphism of finite perfect groups}
For a binary linear code $C\le\F_2^N$, embed each word as a diagonal $N\times N$ matrix and use the five-letter $A_5$ action. Then $g(a)=\wt(a)$, so the complete genus enumerator of the group is the weight enumerator of the code. In particular, deciding whether some nonzero integral second homology class has genus at most $r$ is NP-hard on finite presentations promised to define finite perfect groups with elementary abelian second homology. When the input is the code generator matrix in the specified construction this problem is NP-complete; a proposed word verifies membership and weight by linear algebra. Vardy's theorem provides the deterministic hardness reduction~\cite{vardy}.

Here the finite presentations have polynomial ordinary length. Present $Q$ on the $O(N)$ generators of its elementary abelian base, the fixed generators of $A_5$ and the semidirect action, including all pairwise base commutation relators. For each generator $x_i$ fix a word $w_i$ in commutators representing it in $Q$. For a base generator one may choose the word inside its coordinate copy of the fixed perfect group $H\rtimes A_5$, and for a generator of $A_5$ inside $A_5$. Thus the words have bounded length and are reusable. If $Q=F/R_0$ has relator list $r_j$, present $F/[F,R_0]$ by the relators $[x_i,r_j]$. Each $x_i^{-1}w_i$ is now central, and these elements project to a basis of its free abelianization. Killing them leaves the derived subgroup $F'/[F,R_0]$, the usual universal central extension. Finally append the code row relators by writing each $\beta(x,y)$ as one commutator with $b(u,v)=1$ and multiplying over the diagonal entries and $h$ repetitions. This constructs the input presentation in deterministic polynomial time.

\begin{corollary}\label{index:corollary-33002}
For binary linear codes $C,D$ of common length, $G_C\cong G_D$ if and only if a coordinate permutation carries $C$ to $D$. Every linear Hamming isometry of $C$ lifts to an automorphism of $G_C$.
\end{corollary}
\begin{proof}
A group isomorphism induces an isometry of second homology for surface genus, which becomes a linear Hamming isometry $T:C\to D$. For a code of length $N$ with coordinate functionals $\ell_j$,
\[
           N-2\wt(a)=\sum_{j=1}^N(-1)^{\ell_j(a)} .
\]
Thus the multiplicities of all coordinate functionals, including the zero functional, agree under $T$, by linear independence of characters. Pairing equal functionals gives the required permutation. Conversely permute the appropriate coordinate blocks in both $X$ and $Y$. The resulting automorphism of $Q$ lifts functorially to $U$ and carries each central relator to its permuted counterpart. This gives the claimed isomorphism with the prescribed induced action. The construction therefore also transfers the graph-isomorphism reduction of Petrank and Roth~\cite{pr} to finite presentations of these perfect groups.
\end{proof}

\noindent\emph{Embedded representatives.} 
Can minimum embedded genera be prescribed on every class of a fixed finite torsion subgroup while retaining a common rational Chow motive and integral homology?

\section{Smooth projective threefolds with one rational motive}
\begin{theorem}\label{index:theorem-33002}\label{geom}
For fixed $N,k$ there is one smooth canonically polarized complex projective threefold $X_C$ for each binary $[N,k]$ code $C$, all with isomorphic rational Chow motives, strongly isospectral normalized K\"ahler--Einstein metrics and isomorphic integral homology groups in every degree. Their torsion groups $H_2(X_C,\Z)_{\rm tors}$ identify with their codes, and the least genus of a smoothly embedded connected oriented representative of $a$ equals $\wt(a)$. The homeomorphism type determines the code up to coordinate permutation.

One can simultaneously arrange integral algebraicity in degree four. Each $X_C$ contains a line $\ell$ for its descended polarization and, for every $a\in C$, a smooth connected algebraic curve $D_a$ of genus $\wt(a)$ with
\[
                   a=[D_a]-\deg(D_a)[\ell]\quad\text{in }H_2(X_C,\Z).
\]
Thus the curves attain the optimal genus for their images in group homology. Every nonzero effective curve has positive degree, while the displayed degree-zero difference represents torsion. For an arbitrary additive matrix code in Theorem~\ref{main-33}, the same embedded-genus and algebraicity conclusions hold with rank in place of Hamming weight, on an individual threefold.
\end{theorem}

The number of distinct homeomorphism types at fixed $N,k$ is at least the number of inequivalent binary codes, hence at least the Gaussian binomial $\binom Nk_2/N!$.

\begin{proof}
All the binary codes use the same $U$. Let $C$ have distance at least $\delta$ and let $T\le Q$ have fewer than $2\delta$ generators. Their columns lie in $L_0$ with $\dim L_0<2h\delta$. Every nonzero central code tensor has alternating block rank at least $2h\delta$. Thus the code tensors meet $L_0\otimes L_0$ trivially. Linear projection from $W$ to the embedded code, killing $L_0\otimes L_0$, gives a homomorphic retraction of the inverse image $U_T$ onto its central copy of $C$, through $E$. In particular $U_T\cong(G_C)_T\times C$ over $T$. For each tuple in $Q$ with fewer than $2\delta$ entries, choose such a splitting over its generated subgroup. This matches tuples above that tuple with every marked relation preserved. Taking a single entry and the relation $x^m=1$ proves
\[
      |\Hom(C_m,U)|=|\Hom(C_m,G_C)|\,|\Hom(C_m,C)|.
\]
Here $C_m$ denotes the cyclic group of order $m$. For equal code dimensions the groups $G_C$ have equal order and identical element-order distributions, by divisor inversion. Their regular embeddings in a single symmetric group $\Gamma$ consequently meet each conjugacy class in equal numbers, as the cycle lengths in a regular permutation equal the order of its element.

We give the construction with prescribed curves. For each desired pair $(G_C,a)$ choose a closed oriented surface of genus $g=\wt(a)$ and a monodromy homomorphism into $G_C$ representing $a$, as in Theorem~\ref{main-33}. Choose any smooth projective complex curve $D$ of that genus. By the Riemann existence theorem the monodromy gives an algebraic finite \'etale $G_C$-torsor over $D$, possibly disconnected. Induce it to a $\Gamma$-torsor. Use a separate torsor for each pair and add one trivial $\Gamma$-torsor over $\mathbb P^1$. For each positive-genus curve choose a line bundle of sufficiently large degree, common across the list if desired. Its pullback to the torsor is very ample for sufficiently large degree by the genus formula on its finitely many components. Use $\mathcal O(1)$ for the trivial torsor. Complete linear systems equivariantly embed the torsors in separate linear subspaces of one $\mathbb P(W_0)$, with disjoint images. They are contained in the free locus. Enlarge $W_0$ by copies of the regular $\Gamma$-representation so the nonfree locus has codimension at least four. Indeed each projective eigenspace of a fixed nonidentity element has codimension tending to infinity with the number of added copies.

Write $D'$ for the disjoint union of the torsors in projective space of dimension $m$. We cut out a smooth free three-dimensional complete intersection $Y$ containing $D'$. On the finite quotient of projective space, require the equations to vanish on $D'/\Gamma$. A sufficiently divisible positive power of $\mathcal O(1)$ descends and is ample. At large multiples its sections vanishing on these curves generate their ideal and separate first normal jets at each point of the curves; this follows from Serre generation of the ideal sheaf and its square, or the ideal-to-conormal surjection. The base locus is precisely the prescribed curves. The quotient is smooth on its free locus. General sections cut transversely there off the curves by Bertini. Along the curves failure of independence of $m-3$ vectors in the rank-$m-1$ conormal has codimension three in the section parameters at any one point. The curves have dimension one, so a general tuple avoids all failures. The nonfree locus has codimension at least four and is disjoint from the base locus, so the intersection of $m-3$ general sections misses it. Pulling back gives $Y$ as a smooth complete intersection, with ample canonical bundle by taking the degrees large. It is connected by the complete intersection theorem. Set $X_C=Y/G_C$. For a single matrix code use its group alone as $\Gamma$.

Equal permutation characters give $\Q[\Gamma/G_C]\cong\Q[\Gamma/G_D]$: over $\mathbb C$ this is character theory, and a rational intertwiner with nonzero determinant exists by evaluating the nonzero determinant polynomial on the rational intertwiner space. The graphs of deck transformations define a $\Q[\Gamma]$-action by correspondences on $Y$, and the quotient motive identifies with the summand of its subgroup averaging idempotent by pullback and normalized pushforward. Isomorphic permutation modules give mutually inverse intertwiners between these idempotents, hence isomorphic rational Chow motives. The normalized K\"ahler--Einstein metric on $Y$ is invariant under $\Gamma$ by uniqueness. Almost conjugacy gives strong isospectrality of its quotients by the usual intertwining argument~\cite{sunada}.

Lefschetz gives $\pi_1(Y)=0$ and $\pi_2(Y)=\Z$, with the hyperplane line bundle of degree one on its generator. The ambient action comes from a linear representation, so $\mathcal O_Y(1)$ descends to a polarization on each $X_C$. The Hopf exact sequence for $X_C$ identifies
\[
       H_2(X_C,\Z)\xrightarrow{\ (\deg,\,c_*)\ }\Z\oplus H_2(G_C,\Z)
\]
isomorphically: the spherical image is the kernel of the second coordinate and pairs to one with the polarization. Here $c:X_C\to BG_C$ classifies the universal cover. The first homology vanishes by perfectness. Poincar\'e duality and the universal coefficient theorem give $H_4=\Z$, $H_5=0$ and $H_3$ with torsion dual to $C$ and free rank fixed by the common Euler characteristic. This proves equality of the integral homology groups.

Every surface representing $a$ in $G_C$ admits a lift along $c$ up to homotopy: the fibre $Y$ is simply connected and the domain has dimension two. Alter its degree to zero by adding an appropriate multiple of the spherical generator through a disk, without changing the genus. General position in real dimension six gives a smooth embedding. Conversely every representative in $X_C$ maps to a representative in $BG_C$, proving the genus equality. The least genus of continuous surface maps is a homeomorphism invariant and attains the same value. The binary isometry criterion above now gives the claim about homeomorphism types.

In the induced $\Gamma$-torsor the original $G_C$-torsor is a union of components invariant under $G_C$. Its quotient embeds in $X_C$ as the specified $D_a$ with its original monodromy. A component of the trivial torsor similarly descends to a degree-one $\ell\cong\mathbb P^1$. The pair $(\deg,c_*)$ therefore sends $[D_a]-\deg(D_a)[\ell]$ to $(0,a)$. The line accounts for the free generator. Poincar\'e duality now shows every integral class of $H^4(X_C,\Z)$ is algebraic. All varieties, cycles and correspondences may be taken over a common number field. Indeed, choose the base curves over $\overline{\Q}$; their finite \'etale covers descend there by invariance of the geometric \'etale fundamental group of a smooth proper curve under extension of algebraically closed fields in characteristic zero. The embeddings and the Bertini choices are then available over $\overline{\Q}$. Finite presentation descends this finite list of data to a number field. The common rational motive gives equal point counts over every residue-field extension at every finite place of common good reduction, by smooth proper base change and the trace formula.
\end{proof}

\begingroup
\let\Z\undefined
\let\Z\undefined \newcommand{\Z}{\mathbb Z}\let\Q\undefined
\let\Q\undefined \newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}
\let\F\undefined
\let\F\undefined \newcommand{\F}{\mathbb F}\let\Hom\undefined
\let\Hom\undefined \newcommand{\Hom}{\operatorname{Hom}}\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Br}{\operatorname{Br}}\let\Irr\undefined \newcommand{\Irr}{\operatorname{Irr}}
\let\rk\undefined
\newcommand{\rk}{\operatorname{rk}}\newcommand{\Mat}{\operatorname{Mat}}
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{IV. Word counts and unramified Brauer groups}}\begin{center}\large\bfseries IV. Word counts and unramified Brauer groups\end{center}\nopagebreak\label{partIV}

\section{What every single equation can count}
For a word $w$ on $r$ variables and a finite group $G$, put
\[
 N_w(G)=\#\{(x_1,\ldots,x_r)\in G^r:w(x_1,\ldots,x_r)=1\}.
\]
The word and its variables are labelled. These counts give the number of homomorphisms into $G$ from every finitely generated group with a one-relator presentation. For a faithful complex linear representation $V$ of $G$, Bogomolov's theorem identifies $\Br_{\rm nr}(\C(V)^G)$ with the subgroup $B_0(G)$ of $H^2(G,\Q/\Z)$ restricting trivially to every bicyclic subgroup \cite{bog,mor}. Here bicyclic means abelian and generated by at most two elements.

\begin{theorem}\label{index:theorem-33003}\label{main2-33}
Given finite abelian groups $A_1,\ldots,A_s$, there are finite perfect groups $G_1,\ldots,G_s$ such that
\begin{enumerate}
\item $N_w(G_1)=\cdots=N_w(G_s)$ for every $r$ and every $w\in F_r$;
\item the integral Schur multipliers $H_2(G_i,\Z)$ are isomorphic, and for every faithful complex representation $V_i$ one has
\[
 \Br_{\rm nr}(\C(V_i)^{G_i})\simeq B_0(G_i)\simeq A_i .
\]
\end{enumerate}
The groups have the same order, the same number of elements of each order and the same multiset of irreducible complex character degrees. For a list $(0,\Z/p)$ one can take two groups which have different numbers of solutions of the two simultaneous equations $[x,y]=[x,z]=1$. Each group in this pair has exactly one nonabelian composition factor, $A_5$.
\end{theorem}

Thus the field from the regular representation already distinguishes pairs with different prescribed groups up to stable birational equivalence. The word statistic used here is the size of the fibre at the identity. The full distribution across target elements is studied by Cocke and Ho \cite{ch}. On the representation-theoretic side, ranks of commutator matrices already occur in formulas for character degrees of $p$-groups \cite{ov}. Here every word is allowed and the targets are perfect.

\section{The central quotients}
We recall the part of the matrix construction of Part~III that controls simultaneous commutators. Fix $R=\Z/p^e$, with $e\ge1$, and matrix sizes $a,b$. There is a finite superperfect group $U$ (its first and second integral homology vanish) with an additive central embedding $M\mapsto z_M$ of $\Mat_{a\times b}(R)$. For an additive subgroup $D$ of these matrices put $G_D=U/z_D$. Its universal central extension is $U$, so $H_2(G_D,\Z)=D$. We use three properties of this construction.
\begin{enumerate}
\item The least number of commutators in $U$ with product $z_M$ is the number of nonzero Smith entries of $M$. In particular the classes of maps from tori into $BG_D$ are exactly those $M\in D$ with at most one nonzero Smith entry.
\item Every change of row and column bases on the whole matrix space lifts to an automorphism of $U$ acting on all the $z_M$ by that change.
\item Over $\F_p$, two rank-one matrices $M=u\otimes v$ and $N=u\otimes v'$ sharing their column line admit $x,y,z\in U$ with $[x,y]=z_M$ and $[x,z]=z_N$. If both their column lines and their row lines are independent pairs, no such triple exists.
\end{enumerate}
For completeness we give the construction and the bounds needed for these facts.
Take $J=A_5$ in its doubly transitive action of degree five, or degree six if $p=5$. The augmentation summand $H$ of its permutation module has positive rank $h$, perfect invariant dot product $b_0$ and zero coinvariants. The pairing identifies $(H\otimes H)_J=R$: the tensor square of the full permutation module has two orbits, and splitting off the constant summand leaves a free rank-one summand on which the contraction is surjective. Set $X=R^a\otimes R^h$, $Y=R^b\otimes R^h$, $L=X\oplus Y$ and $Q=(H\otimes L)\rtimes J$. This group is perfect. Let $U$ be its universal central extension, which is finite and superperfect \cite{brown2}.

For $u,v\in H$ and $x,y\in L$, the commutator in $U$ of lifts of $u\otimes x$ and $v\otimes y$ is central, biadditive, and unchanged by the diagonal action of $J$ on $u,v$. Since $R$ is a quotient of $\Z$, it has the form $b_0(u,v)\beta(x,y)$ for a bilinear central pairing $\beta$. The central extension of $Q$ with cocycle
\[
 (u\otimes x,v\otimes y)\longmapsto b_0(u,v)x\otimes y\in L\otimes L
\]
on the vector subgroup, with $J$ acting trivially on the central coordinate, receives a map from $U$. It sends $\beta(x,y)$ to $x\otimes y-y\otimes x$. Thus $\beta$ embeds $X\otimes Y$ centrally in $U$, by projecting its image onto the $X\otimes Y$ block. Amplify $M$ to $M'=M\otimes I_h$ in this block and call its image $z_M$. These definitions are functorial for spatial changes of basis, which act on $Q$ and lift to its universal central extension. Acting by the same changes on the $h$ copies gives property (2).

If $M$ has $s$ nonzero Smith entries, decompose $M'$ as $hs$ simple tensors. Any $h$ of these are realized in a single commutator by summing their left factors against a basis of $H$ and their right factors against the dot-dual basis. For two matrices with the same left factor this construction can use the same first element in $U$.

For the reverse bound, project $k$ elements of $U$ to $Q$. Their vector coordinates lie in $H\otimes L_0$ for a free direct summand $L_0\le L$ of rank at most $hk$: apply Smith reduction to the $hk$ spatial columns. The subgroup they generate in $Q$ has the same property since $J$ acts on the $H$-factor. On its inverse image in the cocycle extension, reduction of the central coordinate modulo $L_0\otimes L_0$ is a homomorphism. If $z_M$ is a product of commutators in these elements, the alternating block matrix with entries $M'$ and $-(M')^t$ therefore lies in $L_0\otimes L_0$. Its image has $2hs$ nonzero Smith entries. A submodule of the free $R$-module $L_0$ has at most $hk$ generators, giving $2s\le k$. This proves (1), since a product of $s'$ commutators uses $2s'$ entries and a surface relator represents its product of lifted commutators in the Schur multiplier. Over a field, the support in $L$ of the alternating matrix for a rank-one tensor is the direct sum of its amplified column and row lines. Two tensors independent on both sides have combined support of dimension $4h$. The three entries of a simultaneous commutator would put it in dimension at most $3h$. This proves (3). The abelian normal subgroup of $Q$ and the central kernel of $U\to Q$ show that $A_5$ is the only nonabelian composition factor.

Let $D_1$ denote the subgroup of $D$ generated by the matrices with precisely one nonzero Smith entry. A bicyclic group has second integral homology equal to its exterior square, generated by the image of the fundamental class of a torus. Since $\Q/\Z$ is injective, the universal coefficient theorem and (1) give
\begin{equation}\label{bzero}
 B_0(G_D)=\Hom(D/D_1,\Q/\Z).
\end{equation}
For any word put $n_w(z)=\#\{\boldsymbol u\in U^r:w(\boldsymbol u)=z\}$. Each tuple downstairs has $|D|^r$ lifts, giving
\begin{equation}\label{word}
 |D|^r N_w(G_D)=\sum_{M\in D}n_w(z_M).
\end{equation}
Automorphisms preserve $n_w$. Hence two matrix subgroups of the same ambient space with identical numbers of matrices in each Smith type have equal single-equation counts for all words. Over a field the converse holds at fixed dimension of the subgroup and fixed matrix dimensions. Indeed, for the genus-$g$ surface word, property (1) gives zero on rank $j>g$ and strict positivity on rank $g$. Equation \eqref{word} is triangular with positive diagonal in the numbers of matrices of ranks $1,2,\ldots$. For the first $g$ genera the counts recover precisely the first $g$ entries in this triangular system.
\section{A line and a conic over every prime power}
In $\Mat_{2\times4}(R)$ use the free rank-three matrix spaces
\[
 P(a,b,c)=
 \begin{pmatrix}a&b&c&0\\0&0&0&c\end{pmatrix},\qquad
 Q(a,b,c)=
 \begin{pmatrix}a&b&0&0\\b&c&0&0\end{pmatrix}.
\]
Write $D_P,D_Q$ for their images. Say that a triple is primitive when at least one coordinate is a unit. Write $v(0)=e$.
\begin{lemma}\label{index:lemma-33002}
The spaces $D_P,D_Q$ have identical Smith-type distributions. Their quotients by the subgroups generated by matrices with one nonzero Smith entry are $R$ and $0$, respectively.
\end{lemma}
\begin{proof}
At a primitive triple the first Smith entry is a unit. The second entry has valuation $v(c)$ for $P$, since its two rows have disjoint coordinate supports and the first row is unimodular. For $Q$ the valuation is $v(ac-b^2)$. Over $\F_p$ the equations $c=0$ and $ac-b^2=0$ each have $p^2-1$ nonzero solutions. Their projectivizations are a line and the smooth conic parametrized by $[u:v]\mapsto[u^2:uv:v^2]$. At any nonzero zero at least one partial derivative is a unit, also in characteristic two: on the conic at least one of $a,c$ is nonzero. Thus for $1\le t\le e$ the number of primitive triples at which the indicated polynomial vanishes modulo $p^t$ is, in either case,
\[
 (p^2-1)p^{2(t-1)+3(e-t)}.
\]
Each smooth solution lifts in $p^2$ ways to the next level; the last $e-t$ digits are arbitrary. Differences of these counts give the entire valuation distribution. A nonzero nonprimitive triple is uniquely $p^d$ times a primitive triple over $\Z/p^{e-d}$. Multiplication shifts its Smith valuations by $d$, recording a zero entry by the terminal valuation $e$. The zero triple supplies the same zero matrix on both sides.

The first row of $P$ generates the ideal $(a,b,c)$ and the second the ideal $(c)$ on disjoint coordinates. Its Smith entries consequently have valuations $\min(v(a),v(b),v(c))$ and $v(c)$. Its matrices with one nonzero entry in Smith form generate exactly the plane $c=0$. For $Q$ the matrices corresponding to $(1,0,0),(0,0,1),(1,1,1)$ all have one nonzero Smith entry and generate the entire module.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main2-33}]
Equations \eqref{bzero} and \eqref{word} give one pair with Bogomolov multipliers $R^\vee\simeq\Z/p^e$ and $0$ and with common Schur multiplier $R^3$. For the prescribed list, write all its groups as direct sums of cyclic prime-power groups. For each prime power take as many copies of its pair as the largest multiplicity of that elementary divisor in the list. In row $i$ choose the $P$ alternative in the prescribed number of slots and $Q$ in the rest. Form the direct product in each row. Word counts multiply. The homology Künneth formula gives the sum of the Schur multipliers, since all factors are perfect. In that sum torus classes project to torus classes in each factor and include all individual factor torus classes. Taking annihilators gives the required direct sums of Bogomolov multipliers. For an all-zero list the same perfect group may be used throughout.

The trivial word recovers the order and power words give the element-order distribution by divisor inversion. For the genus-$g$ surface word $s_g$ the classical surface counting formula \cite{surface} gives
\[
 N_{s_g}(G)=|G|^{2g-1}\sum_{\chi\in\Irr(G)}\chi(1)^{2-2g}.
\]
For equal group orders these power sums determine the multiplicities of all character degrees: the numbers $d^{-2}$ are distinct, so finitely many successive moments invert their Vandermonde matrix. Wedderburn's decomposition gives the isomorphism of the complex group algebras.
\end{proof}

\section{Two simultaneous equations}
Over $\F_p$, let $U$ be the common group for $D_P,D_Q$. For $M,N$ in either space let $t(M,N)$ count ordered triples in $U$ with $[x,y]=z_M$ and $[x,z]=z_N$. Then
\[
 |D|^3\sum_{x\in G_D}|C_{G_D}(x)|^2=\sum_{M,N\in D}t(M,N).
\]
Only rank-zero and rank-one matrices contribute. The entire contribution of linearly dependent ordered pairs is the same for both spaces. Indeed each has $p^2-1$ nonzero rank-one matrices, the group of changes of row and column bases is transitive on rank-one matrices, and it sends $(M,\lambda M)$ to $(M',\lambda M')$; the pairs $(0,M)$ are handled in the same way. In $D_Q$, independent rank-one matrices give distinct points of the conic, so their column and row lines are independent on both sides. Property (3) gives $t(M,N)=0$. In $D_P$ every independent rank-one pair shares the first column direction in the target $\F_p^2$. Property (3) gives $t(M,N)>0$, and such pairs exist at every prime. The strict inequality proves the last assertion. Equivalently the finitely presented source $\Z\times F_2$ distinguishes this pair by its homomorphism counts.
\section{All systems in a bounded number of variables}\label{hidden}
A single word probes the ranks of individual matrices. A system of
words probes their relative positions. To make the latter test
ineffective we arrange that small sets of rank-one directions have
independent columns and independent rows. One long relation among
those directions then changes the unramified Brauer group.

\begin{theorem}[Prescribing the Bogomolov multiplier]\label{index:theorem-800001}\label{th:hide}
Fix $k\ge1$ and finite abelian groups $A_1,\ldots,A_s$. There exist
finite perfect groups $G_i$ of the same order, with isomorphic integral
Schur multipliers, for which
\[
 \Br_{\rm nr}(\C(V_i)^{G_i})\simeq B_0(G_i)\simeq A_i
\]
for every faithful complex representation $V_i$. For every group $F$
generated by at most $k$ elements, $|\Hom(F,G_i)|$ is independent of
$i$. In fact the sets $G_i^k$ admit bijections intertwining every
Nielsen transformation and preserving the kernel of each marked
tuple. For fixed $A_i$ one may take $\log|G_i|=O((k+1)^2)$.
\end{theorem}

We first construct two matrix spaces over $R=\Z/p^e$. For a matrix
over $R$ its rank is the number of nonzero elementary divisors.
Equivalently it is the minimal number of generators of its image or
the least length of an expression as a sum of simple tensors. Both
descriptions follow from Smith reduction. In particular rank is
subadditive. Put $d=2^e(k+1)$, $b=8(d+1)$ and $n=128b$.

\begin{lemma}[Two bases]\label{index:lemma-800001}\label{hide-bases}
There is an invertible matrix $A$ over $R$ such that the following
properties hold.
\begin{enumerate}
\item Every choice of at most $b$ columns from $[I\ A]$ or from
$[I\ A^{-\mathsf t}]$ extends to a basis.
\item If
\[
 M(x,y)=\operatorname{diag}(x)-A\operatorname{diag}(y)A^{-1}
\]
has rank at most $k$, then one can subtract a common scalar from
all $2n$ entries of $(x,y)$ so that exactly $\rk M(x,y)$ entries
remain nonzero.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a uniform matrix $A_0$ over $\F_p$. The probability of
invertibility is $\prod_{j=1}^n(1-p^{-j})>1/4$ by keeping the first
two factors and bounding the remaining product below by
$1-\sum_{j\ge3}2^{-j}$. A dependence in the first assertion yields
$u+A_0v=0$ or $u+A_0^{\mathsf t}v=0$ with $v\ne0$ and combined
support at most $b$. For the inverse transpose multiply the dependence
by $A_0^{\mathsf t}$ and interchange the roles of $u,v$.
The bad probability is at most
\[
 2p^{-n} p^b\sum_{j\le b}\binom{2n}j
 \le 2p^{11b-n},
\]
since $(2\exp(1)n/b)<2^{10}$.

For fixed $x,y$ over $\F_p$ let $a_t,c_t$ count their entries equal
to $t$. If no common shift leaves fewer than $b$ entries, then
\[
 \#\{(i,j):x_i\ne y_j\}
 = n^2-\sum_t a_tc_t
 \ge n^2-\tfrac14\sum_t(a_t+c_t)^2\ge bn/2 .
\]
In those positions the entries of
$\operatorname{diag}(x)A_0-A_0\operatorname{diag}(y)$ are independent
and uniform. There are at most $p^{2nd}$ matrices of rank at most $d$,
by factorization. A union bound over the $p^{2n}$ choices costs at
most $p^{2n+2nd-bn/2}$. Together the two bad probabilities are below
$1/4$. Fix a good invertible matrix and lift it to $R$. Independence
modulo $p$ gives split injections over $R$ by unit minors. Consequently
any combination on at most $b$ of the indicated rank-one positions
has rank exactly the size of its support, since independent row and
column changes put those coefficients on a diagonal.

Let $M$ have rank at most $k$. Modulo $p$ the preceding argument
gives a shift leaving at most $k$ nonzero residues. Lift the shift
and those residues, subtract the corresponding sparse matrix and
divide by $p$. The remaining matrix modulo $p^{e-1}$ has rank at
most $2k$, by subadditivity and Smith form. Iterate, with budgets
$2^j k\le d$. The shifts combine to one scalar, and the total support
is at most $(2^e-1)k<b$. Diagonalization on that support proves the
second assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hide}]
Use matrices of size $2n$ and the two free modules
\[
 D=\{\operatorname{diag}(u):u\in R^{2n}\},\qquad
 D'=\{M(x,y)\oplus tI_n:x,y\in R^n,\ t\in R\}.
\]
The kernel in the first block of $D'$ consists precisely of the
common shifts, by Lemma~\ref{hide-bases} at rank zero. Both modules
thus have rank $2n$. The first is generated by rank-one matrices.
In the second, all rank-one matrices lie in the first block and
generate it. Formula~\eqref{bzero} gives Bogomolov multipliers $0$
and $\Z/p^e$, respectively. Both groups have the same order and
Schur multiplier.

Index the $2n$ diagonal units of $D$ by the positions in $(x,y)$.
The corresponding directions in $D'$ are the diagonal units and
the negatives of the conjugated diagonal units in its first block.
The only relation between these directions is the sum of all of
them. Combinations on at most $k$ positions have unique sparse
coordinates, since the difference of two such expressions uses
fewer than $2n$ positions.

\smallskip\noindent\textit{The central coordinates.}
Take any finite list of words on $k$ letters. Apply integral row
operations to the matrix of exponent sums by swapping words,
inverting one, or multiplying one by another. These operations
preserve the common solution set at the identity. Integral column
operations are Nielsen changes of variables and preserve its size.
Thus the exponent matrix may be assumed diagonal, with entries $d_j$
and zeros in the remaining rows. Put $Z=\ker(U\to Q)$.

For $D$ the number of solutions in the quotient, multiplied by
$|D|^k$, is
\[
 \sum_{(M_j)\in D^m}
 \#\{\boldsymbol x\in U^k:w_j(\boldsymbol x)=z_{M_j}
                          \text{ for }1\le j\le m\}.
\]
Changing $M_j$ by $d_jN$ for $N\in D$ leaves this summand unchanged.
Multiply the $j$th entry of the tuple by $z_N$. Diagonality ensures
that no other equation changes. Hence sum instead over $D/d_jD$
in row $j$, multiplying by $\prod_j|d_jD|$. These factors are the
same for $D'$. Write $a_j=\min(e,v_p(d_j))$, with $v_p(0)=\infty$.
The two modules embed after reduction modulo $p^{a_j}$, since a basis
of each remains independent modulo $p$. A row with $a_j=0$ has just
the zero target.

\smallskip\noindent\textit{One support for every row.}
Suppose a summand is nonzero. In the projection of the tuple to $Q$
the $k$ vector parts have at most $hk$ spatial columns. Their
projections to $X$ lie in a free direct summand $L_0\subset X$ of
rank at most $hk$. Map $U$ into the tensor-square extension of
Part~III and retain its $X\otimes Y$ central coordinate. Each
$z_M$ maps to $M\otimes I_h$. In evaluating a word, the cocycle
terms, including those from inverses, all belong to $L_0\otimes Y$,
since $J$ acts on $H$ alone. The input central coordinates enter
linearly with the exponent sums. Thus for every $j$
\[
        (p^{e-a_j} M_j)\otimes I_h\in L_0\otimes Y.
\]
This step allows arbitrary powers in the equations.

Each scaled matrix has rank at most $k$. In $D'$ its last block
vanishes since $n>k$. By Lemma~\ref{hide-bases} it uses at most
$k$ directions, with every nonzero coefficient divisible by
$p^{e-a_j}$ by split independence. Dividing these coefficients gives
a unique sparse description modulo $p^{a_j}$. The diagonal case is
immediate. In fact the union of the supports has size at most $k$.
Otherwise take the first rows whose union has size $s>k$, so
$s\le2k$. The column module of their concatenated scaled matrices
after amplification has $hs$ nonzero cyclic summands. Indeed the
row and column directions on this union extend to bases, and each
direction contributes $h$ copies of the nonzero ideal generated by
its coefficients. A submodule of $L_0$ needs at most $hk$ generators
by Smith form, a contradiction.

\smallskip\noindent\textit{Matching the sums.}
Match targets supported on at most $k$ positions in the two modules
by their coefficients, row by row at the indicated moduli. Choose
the same lifts of these coefficients. On the union of positions
one change of row basis and one change of column basis send all the
diagonal directions to their partners, absorbing the signs. The
induced automorphism of $U$ matches the two summands. All unpaired
targets contribute zero. This proves equality for every finite
system, with no bound on the number or length of the words.

For the equivariant assertion let $\Delta$ be the finite image of
$\operatorname{Aut}(F_k)$ acting on the disjoint union of the tuple
sets. Fix a kernel $K$ occurring there. Membership in the stratum
of kernel $K$ is tested by finitely many word equalities and
inequalities, by choosing a separating word for each other kernel.
Fixed points of any subgroup of the stabilizer $\Delta_K$ impose
only further equations on generators. Inclusion--exclusion gives
equal fixed-point counts for every such subgroup. These counts
determine a finite $\Delta_K$-set by descending induction on the
orders of point stabilizers. Transport an isomorphism along the
orbit of $K$. This also proves the assertion for an arbitrary
$k$-generated source, by counting kernels containing its relators.

For every elementary divisor in the list use one pair of groups,
selecting the nontrivial side exactly in the rows requiring that
factor. Direct products preserve the counts. Perfectness removes
the cross term in second homology, and the torus-generated subgroup
is the direct sum of those in the factors. Finally $Q=V\rtimes A_5$
has $\log|V|=O(k+1)$ for each fixed factor. In the homology spectral
sequence for $Q$, total degree two uses only $\bigwedge^2 V$,
$H_1(A_5,V)$ and $H_2(A_5,\Z)$ up to subquotients. The middle term
has order at most $|V|^{60}$ by the bar complex. This proves the
size bound for $U$ and its quotients.
\end{proof}

\begin{corollary}[Torus classes on isospectral threefolds]\label{index:corollary-800001}\label{toral}
For any finite list $A_i$ and genus bound $g$ there are smooth
canonically polarized complex projective threefolds $X_i$ with
isomorphic integral homology, one rational Chow motive and strongly
isospectral normalized K\"ahler--Einstein metrics. For every compact
Riemann surface of genus at most $g$, each map to a common base has
equally many lifts to the $X_i$. Nevertheless
\[
 H_2(X_i,\Z)_{\rm tors}/
 \langle f_*[T^2]: f:T^2\to X_i,\ \deg f_*[T^2]=0\rangle
 \simeq A_i .
\]
Here maps from the real torus are continuous and degree pairs with
the common descended polarization.
\end{corollary}
\begin{proof}
Use Theorem~\ref{th:hide} with $k\ge 2g+2$. Regular embeddings into
a common symmetric group give equal numbers of subgroup fixed
points by the calculation in Theorem~\ref{curves}. Use the common
free complete intersection of Theorem~\ref{geom}; no prescribed
curves are needed. The same motive and homology argument applies
since the groups are perfect with one Schur multiplier. A map from
a curve has monodromy generated by at most $2g$ elements, proving
the lift assertion. The Hopf sequence identifies torsion with the
Schur multiplier. Every torus map into the classifying space lifts
up to homotopy, and adding a sphere adjusts the degree to zero.
Hence the displayed quotient is dual to the Bogomolov multiplier
by \eqref{bzero} and is abstractly isomorphic to $A_i$.
\end{proof}

\begin{research}\label{index:research-800001}
Can the same finite perfect groups simultaneously have the same
counts for every single equation in arbitrarily many variables
and for every system in at most $k$ variables, with prescribed
Bogomolov multipliers?
\end{research}

\par\endgroup
\par\endgroup

\end{document}